\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
 pdftitle={A candidate proof of Boyd's conductor 231 Mahler measure identity},
 pdfauthor={Huimin Zheng},pdfkeywords={Boyd conjecture, Mahler measure, conductor 231, synthetic arithmetic cohomology, K2, elliptic regulator},pdfsubject={Mahler measure, elliptic regulators and synthetic arithmetic cohomology}]{hyperref}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\OO}{\mathcal O}
\newcommand{\dd}{\mathrm d}
\newcommand{\eps}{\varepsilon}

\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}

\DeclareMathOperator{\Pic}{Pic}

\DeclareMathOperator{\den}{den}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\title{\bfseries A candidate proof of Boyd's conductor \(231\)\\ Mahler measure identity}
\author{Huimin Zheng}
\date{31 December 2026\\[3pt]\small\textsc{For independent review}}
\begin{document}
\maketitle
\begin{abstract}
Boyd's conductor 231 conjecture predicts that the logarithmic Mahler measure $\mu=m(7+x+x^{-1}+y+y^{-1})$ equals $L'(E,0)/2$ for $E:V^2=X(X^2+41X+16)$. We present a candidate proof using elliptic regulators and synthetic arithmetic cohomology. Under the arithmetic comparison, common section diagram and quantitative geometric estimates stated in the paper, the ratio $L'(E,0)/(2\mu)$ is rational with denominator below $3\cdot 2^{28300}$. A seven-dimensional quotient of a path algebra gives five independent observations modulo three, while a splitting at the prime-to-three part of the denominator forces them to factor through three scalars. We bound the cost of two interpolation steps using the augmentation filtration. An independent interval computation places the ratio within $10^{-9000}$ of one, which forces equality given the denominator bound.
\end{abstract}
\noindent\textbf{Status and use of AI.}
OpenAI Codex and its subagents developed the mathematical arguments, searched the literature, wrote the text and computational checks, and performed internal review. The proof has not been checked by a human, externally peer reviewed or formally verified. The main dependencies are listed in Hypotheses~\ref{hyp:arith}, \ref{hyp:wire} and \ref{hyp:geom}.

\smallskip
\noindent\textbf{Computations and correspondence.}
The \href{https://github.com/huiminZheng-collab/boyd-conductor-231-mahler-measure}{project repository} contains the sources, verification scripts and the interval transcript. The author welcomes corrections via the repository.

\section{The proposed identity and the height problem}
For a Laurent polynomial \(P\) in two variables let
\[
 m(P)=\int_0^1\!\!\int_0^1
       \log|P(e^{2\pi i s},e^{2\pi i r})|\,\dd s\,\dd r .
\]
Write \(P_7=7+x+x^{-1}+y+y^{-1}\) and \(\mu=m(P_7)\).
Since \(P_7\ge3\) on the torus, \(\mu\ge\log3\).
The smooth completion of
\(U:x_E+x_E^{-1}+y_E+y_E^{-1}=-7\)
is an elliptic curve of conductor \(231\). We use the model
\[
 E:\quad V^2=X(X^2+41X+16).
\]
In Boyd's table the ratio \(L'(E,0)/\mu\) is predicted to be \(2\)
\cite[Table 1]{Boyd}. The reciprocal convention occurs in the numerical table of \cite{Rogers}. Set \(\lambda=L'(E,0)/(2\mu)\).
The minimal model in Appendix~\ref{app:arith} is the curve \href{https://www.lmfdb.org/EllipticCurve/Q/231/a/}{LMFDB 231.a4} (Cremona 231a1). The problem addressed here is how to pass from a common rational relation between two regulators to a bound on its denominator.

The key distinction is between two reductions of the same geometric construction. At the hypothesized denominator the extension splits, whereas reduction modulo three retains five independent observations. We combine both reductions at a common finite level. The upper and lower bounds below apply to exactly the same constrained image.

\begin{theorem}[Denominator bound and equality]\label{thm:main}
Assume the arithmetic comparison in Hypothesis~\ref{hyp:arith}, the section and capacity input in Hypothesis~\ref{hyp:wire}, and the geometric estimates in Hypothesis~\ref{hyp:geom}. Then
\[
                         \den(\lambda)<3\cdot2^{28300}<10^{8520}.
\]
If in addition
\begin{equation}\label{eq:interval}
                              |\lambda-1|<10^{-9000},
\end{equation}
then \(m(P_7)=L'(E,0)/2\).
\end{theorem}
Appendix~\ref{app:geometry} develops the quantitative estimates for Hypothesis~\ref{hyp:geom}. Appendix~\ref{app:arith} discusses the arithmetic comparison and gives an independent enclosure for \eqref{eq:interval}. The denominator conclusion does not use \eqref{eq:interval}. The critical comparison is between a loss growing as the number of bits of a prospective denominator and a loss growing as the logarithm of that number of bits.

\subsection{Arithmetic inputs and normalizations}
Write \(\xi=\{x_E,y_E\}\). For a coefficient prime \(\ell\) use the ordinary group
\[
 H_\ell=H^1(\Q,T_\ell E(1)),\qquad
 T_\ell E(1)\simeq H^1_{\mathrm{\acute et}}(\bar E,\Z_\ell(2)).
\]
The symbol class \(z_{\xi,\ell}\) uses the Kummer cup product on \(U\) followed by the Hochschild--Serre edge map. All four boundary points have tame symbol one. After inverting slots to give poles, their orders agree and the ratio of leading coefficients is \(-1\). The sign in the tame symbol cancels this ratio. Localization on the geometric curve gives the compact lift of the edge class. The boundary module is the kernel of summation on four copies of \(\Z_\ell(1)\), with no rational invariants, so the integral lift is unique.

To specify the normalization of the other class, put
\[
 c_0(\tau)=\frac{\eta(\tau)\eta(33\tau)}{\eta(3\tau)\eta(11\tau)},
 \quad c_7(\tau)=c_0(7\tau),\quad
 u_T=(c_0c_7)^3,\quad v_T=c_0/c_7 ,
\]
where \(\eta\) denotes Dedekind's eta function. Here \(T\) denotes the degree-ten trace of the symbol of these units from \(X_0(231)/W_{33}\) to \(E\). The pushforward along the degree-twenty map from \(X_0(231)\) is \(2T\). The trace is applied to the entire symbol. Its prescribed real normalization is \(R_E(T)=3L'(E,0)/2\) for the orientation with \(R_E(\xi)=\mu\).

\begin{hypothesis}[Arithmetic comparison]\label{hyp:arith}
The number \(\lambda\) is rational. At every coefficient prime there is an integral ordinary class \(z_{T,\ell}\in H_\ell\) satisfying
\[
        z_{T,\ell}=3\lambda z_{\xi,\ell}
                    \quad\text{in }H_\ell\otimes_{\Z_\ell}\Q_\ell.
\]
The image of \(z_{\xi,2}\) in the torsion-free quotient of \(H_2\) is primitive. We use the integral Kummer normalization above without a prime-dependent rescaling.
\end{hypothesis}

For the positive sample \((E,1)\) of \cite[Definition 7.14]{SAC3}, fix invariant rational Betti lifts for the split mark \(b\) and the two symbol marks. Suppose the local finite conditions have been verified, the degree-one strict group at \(2\) has dimension at most two, and the real determinant ratio in column order \((b,T)\), \((b,\xi)\) is \(3\lambda\), with nonzero denominator. By \cite[Corollary 86.5]{SAC3}, the strict relations at \(2\) are obtained from a rational relation space, and every rational relation holds on the real columns. A nonzero such relation has nonzero \(T\) coefficient, since the other two columns are independent over \(\R\). Normalize the \(T\) coefficient to one and take determinants with \(b\). The \(\xi\) coefficient must be \(-3\lambda\). The same rational relation holds at every finite place, where forgetting the lift kills \(b\). Local finiteness, for which \cite[Lemma 24.3]{SAC5} gives a model criterion, and integrality in the specified normalization are separate requirements.

\section{A certificate at the auxiliary prime three}\label{sec:cup}
\begin{lemma}\label{lem:cup}
The image of \(z_{\xi,3}\) in \(H^1(\Q,E[3](1))\) is nonzero. Its restriction to every number field of degree prime to \(3\) remains nonzero.
\end{lemma}
\begin{proof}
Work over \(\F_{43}\), using \(\omega=6\) to identify the third roots of unity with \(\Z/3\). On the finite \'{e}tale cover \(\pi:\widetilde U\to U\) given by \(s^3=x_E\), let
\[
  \sigma(s,y_E)=(\omega s,y_E),\quad
  \iota(s,y_E)=(s^{-1},y_E),\quad v=s+s^{-1}.
\]
Take \(P=(8,35)\), \(Q=(34,17)\) and put
\[
 D_0=(1-\iota_*\sigma_*)([P]+[Q]),\qquad
 h=\frac{y_E+22+37v}{(v-35)(v-10)}.
\]
The four values of \(v\) at \(P,Q,\sigma P,\sigma Q\) are \(35,10,31,28\).
If \(a=22+37v\), then
\[
  (a+y_E)(a+y_E^{-1})=a^2-(v^3-3v+7)a+1
             =-37(v-35)(v-10)(v-31)(v-28).
\]
The numerator vanishes on the opposite branches at the first two points and on the specified branches at the last two. All four roots are simple and avoid the branching of the two involutions. Since \(\sigma\iota\sigma=\iota\), this gives
\[
 \operatorname{div}_{\widetilde U}h=(1+\iota_*)(\sigma_*-1)([P]+[Q])
                    =(\sigma_*-1)D_0 .
\]
At \(s=0,\infty\) the two branches have \(y_E\)-orders \(3,-3\) and \(h\)-orders \(1,-1\), respectively. The boundary is totally ramified with residue degree one. Thus \(N_\pi(h)/y_E\) is constant on the completion. At \((s,y_E)=(2,7)\) the three conjugate values of \(h\) have product \(7\). Hence \(N_\pi(h)=y_E\).

The norm calculation gives a splitting of the symbol algebra. To read the cup in degree two with finite coefficients we must also determine a determinant line. On \(\mathcal V=\pi_*\OO_{\widetilde U}(D_0)\) let \(T_0\) be multiplication by \(s\) and \(S_0\) the operator \(h(\sigma^{-1})^*\). The divisor identity makes \(S_0\) an automorphism. They satisfy
\[
 T_0^3=x_E,\qquad S_0^3=y_E,\qquad S_0T_0=\omega^{-1}T_0S_0.
\]
After adjoining both cube roots these matrices, divided by the roots, can locally be written \(A_0=\operatorname{diag}(1,\omega,\omega^2)\), \(B_0 e_j=e_{j+1}\) with cyclic indices. They generate the full matrix algebra. Root changes by \(\omega^i,\omega^j\) act by conjugation with \(A_0^jB_0^{-i}\in\SL_3\). The product of two lifts has scalar discrepancy \(\omega^{ij'}\). This is the Kummer cup, up to the sign convention on transitions. The obstruction to lifting the projective frames of \(\mathcal V\) to \(\SL_3\) also equals the Kummer class of \(\det\mathcal V\) up to sign, by taking cube roots of the determinants of transition matrices. Since \(1,s,s^2\) trivialize \(\pi_*\OO_{\widetilde U}\), this line is \(\OO_U(\pi_*D_0)\).

For this Picard group calculation precompose the identification in Appendix~\ref{app:arith} with \(x_E\mapsto1/x_E\). Thus use \(a'=-y_E/x_E\), \(b'=(1-a')/x_E-4a'\) and
\((X,V)=(4a',4(2b'+a'))\). The four omitted points are \(O,(0,0),(4,\pm28)\), all killed by four. Thus deleting them removes the degree and a \(2\)-group from the Picard group. The divisor class is represented by
\[
 (35,7)-(1,12)+(9,18)-(36,7)=(10,33)=R
             \quad\text{in }E(\F_{43}).
\]
Counting the solutions gives \(48\) points and \(16R=(9,18)\ne O\). Hence \(R\notin3E(\F_{43})\). The Kummer injection \(\Pic(U)/3\hookrightarrow H^2(U,\mu_3)\) now detects the cup.

The open geometric curve has zero second cohomology at these coefficients, and the finite field has \(3\)-cohomological dimension one. Consequently the cup has nonzero edge class. At \(43\) the proper model is smooth and the four boundary sections are disjoint. Proper smooth base change and localization identify the degree-one geometric modules of the open fibers. The cup of the units extends on the open model over \(\Z_{43}\), so its specialized edge class inflates to the unramified class over \(\Q_{43}\). Inflation is injective here. This detects the reduction of the global compact lift already on the open curve. The last assertion follows by restriction and corestriction.
\end{proof}

\begin{lemma}\label{lem:den}
Write \(\lambda=A/B\) in lowest terms, \(B>0\). Under Hypothesis~\ref{hyp:arith},
\[
  2\nmid B,\qquad v_3(B)\le1,\qquad
  z_\xi\bmod n=0\quad\text{for }n=B/3^{v_3(B)}.
\]
The last assertion concerns the ordinary cohomology classes at every prime power dividing \(n\).
\end{lemma}
\begin{proof}
For odd \(\ell\), \(H_\ell\) has no \(\ell\)-torsion. On the model \(b'^2+a'b'=a'^3+10a'^2+a'\), point counts at \(2,5\) give \(4,8\). The determinants \(1-qa_q+q^3\) of \(1-\operatorname{Frob}_q\) on the twist are therefore \(11,136\). Choose \(q=2\) except for \(\ell=11\), when \(q=5\) works. This kills the residual invariants, proving the assertion by the coefficient sequence. Thus \(Bz_T=3Az_\xi\) holds integrally at odd primes. Lemma~\ref{lem:cup} bounds \(v_3(B)\), and every remaining odd prime power dividing \(B\) kills the reduction of \(z_\xi\). At \(2\) use the same relation in the torsion-free quotient and primitivity.
\end{proof}

\section{Seven integral coordinates for the paths}\label{sec:paths}
Let \(K_0=\Q(\sqrt{77})\), \(k_0=\Q(i)\), \(F=K_0 k_0\).
The real embedding has \(\sqrt{77}>0\). Write \(G_J\) for the absolute Galois group of a number field \(J\). Use the twist
\[
 U':\quad 77s^2=(7+x_E+x_E^{-1})^2-4,\qquad x_E\ne0,\qquad o=(1,1).
\]
Over \(K_0\) identify it with \(U\) by
\(y_E=(-7-x_E-x_E^{-1}+\sqrt{77}s)/2\).
The point \(o\) gives a splitting of the arithmetic fundamental group sequence. Let \(\Pi=\pi_1(U'(\C),o)\), a free group of rank five, and \(I\subset\Z[\Pi]\) its augmentation ideal. The actions on finite quotients use the corresponding profinite group via comparison with finite topological covers.

Let \(A_1=I/I^2\) and denote the winding numbers of \(x_E,y_E,x_E+y_E\) by \(a,b,d\). The last function is a unit since \((x_E+y_E)(x_Ey_E+1)=-7x_Ey_E\). On small positive loops around the four punctures, in order of zero--zero, zero--pole, pole--zero and pole--pole, the rows are
\begin{equation}\label{eq:wind}
 \begin{pmatrix}
 1&1&-1&-1\\ 1&-1&1&-1\\ 2&-1&-1&0
 \end{pmatrix}.
\end{equation}
The first three columns have determinant four. The involution of the twist sends \(y_E\) to \(y_E^{-1}\), and
\((x_E+y_E)(x_E+y_E^{-1})=-7x_E\). Thus the span of the three rows is stable. Over every odd modulus, their common kernel maps isomorphically to the compact homology \(H_{\rm c}=H_1(E(\C),\Z)\) reduced at that modulus.

Identify \(I^2/I^3\) with \(A_1^{\otimes2}\), and quotient the truncated algebra by the kernel of \(a\otimes b\) on this layer. This is an integral quotient of rank seven. The rows \(a,b\) transform by \(\chi,\chi\chi_{77}\), where \(\chi\) is cyclotomic and \(\chi_{77}\) is the character of \(K_0\). Hence the kernel is stable at every finite level. After choosing five free loops \(\gamma_i\) and using \(\gamma_i-1\) as first-degree lifts, the algebra is
\[
 \mathcal P=\Z\oplus A_1\oplus\Z e,\qquad vv'=a(v)b(v')e,\qquad
 A_1e=eA_1=e^2=0.
\]
In particular loops are represented by \(1+v+ze\), with law
\begin{equation}\label{eq:law}
  (v,z)(v',z')=(v+v',z+z'+a(v)b(v')) .
\end{equation}
For every odd modulus \(m\) the image contains all \(m^6\) pairs. Its first projection is onto and the commutator of the first two boundary loops gives the central coordinate \(-2\), a unit.

Let \(f_0\) be the coefficient of \(e\), \(c_\infty\) complex conjugation, \(f=f_0+f_0c_\infty\) and \(\theta(\gamma)=f(\gamma-1)\). Both winding rows change sign under \(c_\infty\), so
\begin{equation}\label{eq:theta}
 \theta(\gamma\gamma')=\theta(\gamma)+\theta(\gamma')+2a(\gamma)b(\gamma').
\end{equation}
The output coordinates are augmentation, the three windings, two compact coordinates and \(f\). Their change of basis has absolute determinant eight by \eqref{eq:wind} and the factor two in \(f\). On the submodule \(J\) where the first four vanish, \(f\) and the compact coordinates thus give three independent coordinates over odd coefficients.

\begin{lemma}\label{lem:extension}
On \(J\) in coordinates \((f,H_{\rm c})\) the action of \(g\in G_{K_0}\) is
\[
  \begin{pmatrix}\chi(g)^2&z(g)\\0&\rho(g)\end{pmatrix},
\]
where \(\rho\) acts on compact homology. The cocycle \(z(g)\rho(g)^{-1}\) represents \(\pm2z_\xi\) over \(K_0\) at each odd prime power.
\end{lemma}
\begin{proof}
By \eqref{eq:theta} the defect \(\theta(g\gamma)-\chi(g)^2\theta(\gamma)\) is additive in the geometric variable. Restricted to the common winding kernel it is therefore a row on \(H_{\rm c}\). This proves the matrix description.

Take the Kummer cocycles \(A_x,B_y\) of the two units over \(K_0\). On the geometric group they are \(a,b\). Write \(\gamma g\) using the section at \(o\), and set \(Q(\gamma g)=\theta(\gamma)\). The continuous cochain \(2A_x\cup B_y+\dd Q\) vanishes on pairs of geometric elements by \eqref{eq:theta}. For its mixed edge component, subtract the value on \((g\gamma g^{-1},g)\) from that on \((g,\gamma)\), writing \(g\gamma\) for the action in the following expression:
\[
 \chi(g)^2\theta(\gamma)-\theta(g\gamma)
       +2A_x(g)\chi(g)b(\gamma)-2a(g\gamma)B_y(g).
\]
On the common winding kernel the last two terms vanish. Expressing the remaining row in the transported variable gives \(-z(g)\rho(g)^{-1}\). The compact cohomology class pulls back to the open class by the dual of the homology quotient. By \eqref{eq:wind} restriction to the common winding kernel is inverse to this pullback on the compact summand. This identifies the edge component with twice the integral symbol class reduced at the specified modulus, up to sign.
\end{proof}

\subsection{Basis sizes}
The three real roots of the Weierstrass cubic give a rectangular torus
\(\C/(\Z+iT_{\rm im}\Z)\) with conjugation \(z\mapsto\bar z\). The punctures and the base point lie on the identity component, since their \(X\) coordinates are nonnegative or infinite. Draw the horizontal circle at height \(T_{\rm im}/2\) and a vertical circle in each of the four gaps between punctures, with one passing through \(o\). The four complementary rectangles each contain one puncture, giving a deformation retraction onto the graph. A tree of three horizontal edges and a common half-vertical path from \(o\) give one horizontal and four vertical generators. Conjugation fixes the horizontal circle pointwise and reverses the vertical circles. Changing the common path under conjugation adds a vertical loop and its inverse at the ends, so each conjugated generator has word length at most three.

Each winding row vanishes on the horizontal generator. For any of the three functions \(h\), its vertical winding as a function of the horizontal position \(r\) is constant on a gap and jumps by the order at each puncture. Its average vanishes by integrating \(\partial_r\log |h|\) over the torus, using the Cauchy--Riemann equations and local integrability at the punctures. Its range has length at most the sum of the positive orders, namely two. Thus all five entries have absolute value at most two. Both \(a,b\) have some entry of absolute value one, by the unit jumps. Choose \(i,j\) with \(a_i b_j=\pm1\). The seven columns
\[
           1,\quad\gamma_1,\ldots,\gamma_5,\quad \gamma_i\gamma_j
\]
are an integral basis, since the last column minus \(\gamma_i+\gamma_j-1\) is \(\pm e\). Here \(i=j\) is allowed. In compact homology use horizontal and vertical coordinates, and let \(u_0=(1,0)\), the invariant primitive row. In the \(f\)-row an inverse letter adds a second-degree term of size at most four, and each cross term has the same bound. A word of length three therefore contributes at most \(24\). In particular the full change to output coordinates has row sums of absolute values at most \(2+5\cdot24=122\).

\subsection{Five projections}
Use two copies of the representation. Restrict the first to \(J\) and observe the sum of its \(f\)-coordinate and the \(u_0\)-coordinate of the second copy. In sectors fixing \(F\), the observable rows on the five relevant scalar inputs \((v,w,w')\), of sizes \(1,2,2\), are
\begin{equation}\label{eq:obs}
                 \chi(g)^2 v+z(g)w+u_0\rho(g)w'.
\end{equation}

\begin{proposition}\label{prop:five}
For \(n\) of Lemma~\ref{lem:den}, all the observations \eqref{eq:obs} modulo \(n\) factor through three fixed scalars. Modulo \(3\) there are five disjoint groups of sectors, each of relative measure \(1/144\) in \(G_{k_0}\), on which the observation rows are constant and together invertible.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:extension} the extension splits modulo \(n\) on \(G_{K_0}\), prime power by prime power. Write the coboundary as
\(z(g)=b_*(\rho(g)-\chi(g)^2\operatorname{id})\).
As \(f\) is conjugation invariant, \(z(c_\infty)=0\), and \(b_*\) is a multiple \(b_0u_0\) over the odd modulus. This uses the real quadratic field before restriction to \(F\). By Chinese remaindering we have one \(b_0\) modulo \(n\). The three scalars are \(v-b_0u_0w\) and the two entries of \(w'+b_0w\).

The residual image on \(H_{\rm c}\) over \(\Q\) is \(\GL_2(\F_3)\). At five the trace \(-2\) gives discriminant \(2\bmod3\), so the representation is irreducible. At seven the reduction is multiplicative with minimal discriminant valuation two. Tate uniformization gives a nontrivial inertia transvection modulo three. Conjugating it to another fixed line supplies both elementary subgroups in a suitable basis, hence \(\SL_2(\F_3)\). The determinant is cyclotomic. Restriction to \(F\) keeps the full image, as its quotient over this abelian extension is abelian, the commutator contains \(\SL_2\) by the elementary generators, and \(\sqrt{-3}\notin F\).

The extension restricted to \(F\) is nonsplit by Lemmas~\ref{lem:cup} and \ref{lem:extension}. On the kernel of the pure action the translation is nonzero. Otherwise the cocycle would descend to the pure group, whose first cohomology on this row module vanishes by the central element \(-1\) acting as \(-1\). Indeed comparing a cocycle on the two products with that central element identifies it with a coboundary. Irreducibility gives all nine translations. As \(\chi^2=1\bmod3\), the \(9\cdot8=72\) rows \((1,z,u_0\rho)\) occur equally often over \(F\). Choose
\[
 \begin{pmatrix}
 1&0&0&1&0\\1&1&0&1&0\\1&0&1&1&0\\1&0&0&2&0\\1&0&0&0&1
 \end{pmatrix}.
\]
The determinant is one. Since \(F/k_0\) has degree two each row has the claimed measure.
\end{proof}

\section{Finite coefficients and the capacity bound}\label{sec:wire}
We use the three papers on synthetic arithmetic cohomology, abbreviated SAC, at the fixed revision in the bibliography. The following specifies the section calculus and the scope of its use. All entropies refer to capacity relative to the zero section, in the sense of \cite[Definition 2.3]{SAC2}.

Suppose \(x=\log_2 n\ge28300\), and set
\begin{equation}\label{eq:numbers}
\begin{aligned}
 k&=\lceil\log_3 n\rceil,& m&=3^kn,& L&=\lfloor n/4\rfloor,\\
 D&=\lceil\log_2m\rceil,& u&=\lceil\log_2D\rceil,& t&=2^u .
\end{aligned}
\end{equation}
Thus \(u\ge16\), \(t/2<D\le t\), and \(D<2x+3\).
Fix this \(m\), a common finite Galois level over \(k_0\) splitting the required points and actions, and all pencil data before taking the large section limit. Work throughout on the \emph{saturated site} of \cite[\S30.1]{SAC2}. Use a single distinguished axis for the wire of sections, and leave all other axes at their reference width \(b_{\rm ref}\). Normalize the entropy as \(h_{\rm bits}=b_{\rm ref}h/\log2\), where \(h\) uses natural logarithms. At modulus \(q\) the length is entropy in bits divided by \(\log_2 q\). We keep the same diagram for every divisor \(q>1\) of \(m\).

\begin{hypothesis}[Common section diagram]\label{hyp:wire}
We assume the following applications of the section results of \cite{SAC1,SAC2,SAC3} in the fixed saturated diagram over \(k_0\).
\begin{enumerate}
\item We use the capacity rules of \cite[Proposition 2.4]{SAC2}, the boxes and exact finite coefficient functors of \cite[Definition 54.11, Proposition 54.12 and Corollary 54.13]{SAC1}, and the integral splitting and transfer of \cite[Lemma 9.13 and Theorem 9.15(ii)]{SAC2}. These apply to the chosen wires, global jet kernels and their quotients, including coefficient reduction and inclusion.
\item We use the profile and pencil comparison of \cite[Theorem 14.6 and Corollary 54.13]{SAC1}, global reading as in \cite[Corollary 12.3]{SAC3} and local reading and projection as in \cite[Lemma 30.4, Proposition 30.6 and Lemma 30.8]{SAC2}. The pencil factors for different columns are distinct on the same axis. In each single-factor estimate the other factors are spectators. The arithmetic and polynomial models use the same normalization.
\item The approximation of finite joins of modified local levels by global tests and the bounded splitting argument of \cite[pp.~209, 212--213]{SAC2} apply in this same diagram. All costs hold on every pullback. No uniformity in a simultaneous limit of the modulus and the section scale is assumed.
\end{enumerate}
\end{hypothesis}

We spell out how this input is used. In the notation of \cite[pp.~583--584]{SAC3}, take \(W_j(q)\) with archimedean pole zero and a finite pole of mass \(j\) at the place over two. For duration \(j\) and archimedean pole \(h\) we likewise use finite mass \(j-h\) when positive. These critical representatives identify with the direct sum of the archimedean slots of duration \(j\). The decomposition is obtained by lowering the finite and archimedean poles, respectively, with disjoint changes adding to the width. A section vanishing on a set of sectors can be read after lowering the corresponding poles. Width zero gives the zero section. Pole inclusion \(W_i\to W_j\) for \(0<i\le j\), followed by restriction to duration \(i\), recovers the original section.

We implement these representatives from the outset on the saturated site. In particular the \(W_j\) notation used for the original site in \cite[p.~583]{SAC3} does not require an identification of infinite limiting diagrams on two sites. On fixed finite diagrams the label, coefficient, splitting and relative cost compatibilities are those of \cite[Theorem 9.15(ii)]{SAC2} and \cite[Corollary 54.13]{SAC1}. A winding calculation uses loop endpoints \(o=o\), permitted in \cite[p.~92]{SAC3}. The distinct-endpoint and dyadic hypotheses of the approximation theorem \cite[Theorem 82.3]{SAC3} would prevent a direct application here. We use the two successive global prescriptions of its proof and give the coefficient and numerical arguments below.

A box of side \(S\) on a wire consists of classes locally represented by labels with integer values \(0,\ldots,S-1\), reduced modulo \(q\). We use integer sides. Its entropy is the width times \(\log_2\min(S,q)\). A quiet label represents zero. If \(S\le q'\mid q\), reduction to \(q'\) has trivial zero fiber on this box, because the values in the interval are recovered by recoding their residues. Negation preserves the box by reflection about its midpoint, and adding boxes adds at most their sides. These statements apply to the label classes rather than to a chosen global lift. Operational costs bound the expense of imposing conditions successively on a test, including existence of local witnesses. A map whose values have entropy at most \(h_*\) can be set to zero at cost at most \(h_*\). Products of independent input boxes have additive entropy. In particular, if conditions of total cost \(C\) map a product of entropy \(H_*\) into a set of entropy \(E_*\), and a zero output forces zero initial input, then \(H_*\le C+E_*\). This follows by imposing zero on the output after the conditions.

\begin{definition}\label{def:code}
Start at \(W_1(m)\) with seven raw coordinates in the integral basis of \(\mathcal P\) by degrees. Include them into \(W_{144}(m)\). In each sector apply the action on \(\mathcal P/m\) of the embedding \(\sigma\) fixing \(k_0\), then change to the seven output coordinates of Section~\ref{sec:paths}. The sector convention is that of \cite[Definition 14.5]{SAC3}, so for a sector written \(\gamma\infty\) one uses \(\sigma=\gamma^{-1}\). Require each output to be in a box of side \(L\) at both duration \(144\) and duration \(1\) after restriction. Write \(E_7\) for the entropy in bits of this constrained image.
\end{definition}

The action and final change of coordinates are invertible modulo the odd modulus on the short slot. Hence the encoded image recovers the raw inputs. Nothing here assigns entropy by counting seven ordinary integers.

\begin{proposition}[Upper bound from a splitting]\label{prop:upper}
Under Hypotheses~\ref{hyp:arith} and \ref{hyp:wire}, if \(x\ge28300\), then
\[
                2E_7\le9\log_2L+3x+5,\qquad 7\log_2L-E_7>x-8 .
\]
\end{proposition}
\begin{proof}
Take two independent encoded inputs of total entropy \(2E_7\). First set the augmentation and three windings of the first short output to zero at cost \(4\log_2L\). These four coordinates form an invertible quotient in every sector, so the first raw input lies in \(J\). Now read the sum of the first \(f\)-output and the second \(u_0\)-output on the long slot.

Let \(p_5\) project onto the five groups in Proposition~\ref{prop:five}. Each occupies width \(144/144=1\). On these slots the observation on five scalar inputs is injective modulo \(3\). Indeed if it vanishes, each constant linear form vanishes on its own entire group. Lowering the corresponding archimedean poles costs mass one, leaving the width-one input of that form at width zero. Thus the forms vanish and the five rows are invertible. The same injection holds modulo \(3^k\) by exactness and induction on the coefficient filtration.

The sum of the two box labels has an integer lift of radius at most \(2(L-1)\). Apply integral splitting \cite[Lemma 9.13]{SAC2} with splitting modulus \(n\) and the first pole decrement on the complementary sectors, so the first component is the one of width five. The cost of bounding the projected integer component to radius strictly below \(n\) is at most
\[
             5\log_2\frac{n}{n-2(L-1)}\le5.
\]
Next impose zero on this projection modulo \(n\). The common factorization through three width-one scalars gives cost at most \(3x\). The integer component is zero since a nonzero \(n\)-multiple has radius at least \(n\), by the ball law of \cite[Definition 9.12]{SAC2}. Consequently its image modulo \(3^k\) vanishes. Injectivity just proved kills all five scalar inputs modulo \(3^k\).

On the first copy the subspace with the first four coordinates zero and the last three zero is stable in every sector. On the second, the kernel of compact projection is stable in every sector as well. Thus these five short output coordinates vanish everywhere modulo \(3^k\). They have side \(L<3^k\), so they vanish modulo \(m\) by the zero-fiber property. Set the remaining five short coordinates to zero at cost \(5\log_2L\). Both inputs now vanish. This proves the first inequality. The second follows since \(n/L\le67/16<2^{11/5}\).
\end{proof}

\section{The two tables and the geometric input}\label{sec:tables}
For \(u,t\) in \eqref{eq:numbers} fix
\begin{equation}\label{eq:scales}
\begin{aligned}
 c&=t^{-2},& w&=2^{-250}t^{-2},&\eps&=t^{-4},\\
 \eta&=t^{-4}/20000,& H&=2^{1240}t^6,& \alpha&=2^{-950},\\
 R_0&=t^7,& T_0&=2^{1420}t^7,& M&=2^{1460}t^{14}.
\end{aligned}
\end{equation}
Here \(\eta\) is a numerical parameter. Use one pencil factor for each of the six nonconstant path columns. We describe one factor, suppressing spectators.

Let \(B_3\) denote the compactification of the cover of \(U'\) given by \eqref{eq:law} modulo three. Each puncture has inertia of order three, because its first coordinate is nonzero modulo three and the group has exponent three. Thus the covering degree is \(729\) and the genus is \(973\) by Riemann--Hurwitz. The function \(x_E\) on \(B_3\) gives a pencil of degree \(d_0=1458\). Above the modulus-\(m\) path cover take the double cover defined by a square root of \(x_E-2\) and complete it to a smooth curve \(C\). The two points of \(U'\) above \(x_E=2\) are unramified for \(x_E\) and unramified on the open path covers. Hence the extra double cover is connected and branched, and is unramified at \(o\). The intermediate geometric deck group is nilpotent, so it admits a tower of cyclic prime-degree steps. The degree of \(C\) over \(B_3\) is \(N=2(m/3)^6\), counting both partners.

For a basis loop \(\gamma\ne1\), table \(I\) consists of the \(N\) points above the trivial lift of \(o\) at level three, and table \(J'\) consists of the \(N\) points above the lift given by \(\gamma\) at that level. The two endpoints downstairs coincide. At level three the points are distinguished by their labels. The table index \(J'\) is unrelated to the module \(J\). A point carries its path label modulo \(m\), independently of its partner sign. Work in the pencil coordinates of \cite[\S12]{SAC3} on sections of
\[
           (x_E^*\OO(1))^{Kw/d_0}\quad\text{on }C
\]
for sufficiently divisible \(K\), with parameter \(z=x_E-1\) and affine frame \(1\). The section dimension is \(NKw+O_C(1)\). A rate \(r\) means a norm at most \(\exp(Kr+o(K))\), at fixed finite data. The \(o(K)\) may depend on the cover. The coefficients of \(K\) in the bounds below must be uniform.

\begin{hypothesis}[Quantitative two-table input]\label{hyp:geom}
For \(x\ge28300\) and the scales \eqref{eq:scales}, use the following bounds for all six pencils and all embeddings.
\begin{enumerate}
\item The Taylor matrices through depth \(3w\) have archimedean rate at most \(5w\) and common nonnegative rates over the rational primes with sum at most \(3w(\log308+18\log m)\).
\item Whenever partners are assigned nonnegative depths adding to \(2w\), the Taylor stack has an invertible block on orthonormal coordinates with inverse rate \(R=2^{220}w\), omitting at most \(O_C(1)\) dimensions on either side.
\item In each sector there is a joint partition of the two tables into patches. For every union of patches label it by one and its complement by zero. For each bit there is a polynomial-model test subspace on which all orthonormal readings of that bit, on either table at depth \(2w\), have rate at most \(-20000\). The sum of the limiting relative codimensions of these two test spaces is at most \(1+2\eta\).
\item In each patch there is a reference loop \(\rho_*\). Write the labels seen in sector \(\sigma\) as
\(\sigma(\gamma_i)=\rho_*\alpha_i,\ \sigma(\gamma_j)=\rho_*\beta_j\)
for \(i\in I,\ j\in J'\). The relative labels have integral representatives. The column of \(\alpha_i^{-1}\) has degree-\(r\) entries of size \(<M^r\) for \(r>0\) and constant entry one. Right multiplication by \(\beta_j\) has identity diagonal blocks, no degree-decreasing blocks, and entries \(<M^{r-s}\) in absolute value from degree \(s\) to \(r>s\).
\end{enumerate}
\end{hypothesis}

The choice of a common patch is essential. Independent partitions at the two endpoints would give no estimate on the cancellation of the two large changes of basis. Likewise the degree bounds concern relative labels, without a smallness assertion on \(\rho_*\).

\begin{lemma}[Consequences for arithmetic sections]\label{lem:masks}
Use Hypotheses~\ref{hyp:wire} and \ref{hyp:geom}. Define
\[
     \kappa=(23+54\log m)w,\qquad a_*=2(5w+R)<c.
\]
At every coefficient modulus \(q>1\) dividing \(m\) the following hold.
\begin{enumerate}
\item For a global wire \(W\) of nonnegative width and one table with individual jet kernels \(J_i\) at depth \(w\), the reading
\( W\to\bigoplus_i W/J_i\)
is injective with cokernel of length at most \(\kappa\).
\item At infinity every subset of a table has a Laurent projector, called a mask, of pole cost \(a_*\). The projectors commute with coefficient maps. For the same union of patches as in Hypothesis~\ref{hyp:geom}, the difference of the two masks has image of length at most \(\eps\) through duration \(200\), summed over sectors.
\end{enumerate}
\end{lemma}
\begin{proof}
Simultaneous vanishing leaves a degree-zero line bundle of section dimension at most one. Dividing by \(NKw+O_C(1)\) gives zero kernel length in the global comparison of \cite[Corollary 12.3 and p.~92]{SAC3}. If the initial width is \(h\), each block of jets has limiting row fraction \(1/N\). Its length is at most
\[
      \bigl(h+5w+3w(\log308+18\log m)\bigr)/N .
\]
Summing and subtracting \(h\) proves the first estimate.

For the second assertion write the Taylor stack as the stack of orthonormal readings followed by the block diagonal return to Taylor data. The latter has rate at most \(5w\). Thus the orthonormal stack has reconstruction rate at most \(R+5w\) up to bounded rank. Choose binary selectors retaining one point in each pair. Each singleton is an intersection of two such selections, agreeing just on the desired pair. The perturbations \(w(1\pm v)\), \(|v|<1\), satisfy the partner rule. Proposition 30.6 of \cite{SAC2} now applies with degree two in the selectors. For the comparison of unions of patches, apply the single-table estimate of \cite[Lemma 30.8]{SAC2}. The parameters satisfy
\[
         \frac{200+2a_*}{20000}+\frac12<1,\qquad
                         2\eta(200+a_*)<t^{-4}.
\]
The comparison is weighted by the sector masses, which sum to one. Boundedly many exceptional directions can be removed by intersecting the test subspaces with the inverse images of the good blocks before taking the limit in \(K\).
\end{proof}

\begin{remark}\label{rem:kappa}
The global cokernel bound and the local pole cost play different roles. The assertion \(\kappa<c\) in a preliminary calculation fails for unbounded \(m\) because \(\kappa/c=2^{-250}(23+54\log m)\). For example, the allowed test modulus generated by \(n=6\cdot 2^{2^{250}}+1\) has \(m\ge n^2\) and \(\kappa>c\). Instead the bound needed in bits is
\begin{equation}\label{eq:kappa}
 D\kappa\le 2^{-250}(23/t+54)<55\cdot2^{-250},
\end{equation}
using \(D\le t\) and \(\log m\le D\). Only the local pole cost needs the comparison \(a_*<c\).
\end{remark}

\section{Capacity cost of interpolation}

\subsection{A fixed-modulus bound}
Use a critical representative through duration \(d\le144\) at archimedean pole \(h\), with finite mass \(d-h\) at the place over two. In the application all maxima of the two profiles in a single transformation have width at most \(256\). The pole \(h\) lies between \(-8c\) and zero.

\begin{lemma}\label{lem:digit}
For a single mask of Lemma~\ref{lem:masks}, allowing a different subset in each sector, one can require an input of side \(S\ge1\) to have output of side \(t^{20}S\) at a cost below \(t^{-3}\) bits. A single ordinary splitting to a specified critical representative costs below \(t^{-3}\) with factor \(t^{10}\).
\end{lemma}
\begin{proof}
We use one stage of the construction in \cite[Proposition 30.10, pp.~212--213]{SAC2} and remove its ambiguity in finite coefficients. Let \(\Lambda=t^5\), and take the auxiliary wire of width \(W_*=256\Lambda\) at the output poles. The two cuts for a splitting annihilate, respectively, the modified readings on the unselected and selected subsets. More precisely the modified level for point \(i\) in sector \(v\) is the level at \(-1\) of the convolution of the local pin ramp divided by \(W_*\) with the jet ramp divided by the assigned depth \(s_i=w\). Take the corresponding annihilators \(U_0,U_1\). The true mask splitting belongs to these cuts, and the ambiguity on the output slot is the projection of \(U_0\cap U_1\).

To quantify the latter, shorten each jet depth by the fraction \(2/\Lambda\). The modified levels contain the shortened reads through duration \(d+c\) since
\[
        (d+c)/(256\Lambda)+1-2/\Lambda<1 .
\]
Restoring full depths costs at most \(2(d+c)/\Lambda\) in length, by summing the row fractions over the table and the sector masses. The full stack detects the required duration since \(c\) bounds the inversion rate. Hence the ambiguity has length at most \(290/\Lambda\) after projection. Trivial masks use the full pin for the corresponding reading. The passage from these local levels to cuts in a containing global wire uses the approximation in \cite[Lemma 30.4 and p.~213]{SAC2}. At fixed \(m\), imposing the approximating condition on old witnesses and then reimposing the original condition on new ones costs at most the sum of gap distances times \(\log_2m\). The extra cost tends to zero in this order of limits.

Use bounded splitting of \cite[Proposition 54.12]{SAC1} on the two cuts. To see an explicit constant, split digits into bins of size \(t^{10}S\), omitting the last \(S-1\) places of each bin or the entire short last bin if necessary. The omitted fraction is at most \(2t^{-10}\), so the cost is at most
\[
           -W_*\log_2(1-2t^{-10})\le6W_* t^{-10}.
\]
When the new side reaches the modulus all digits already fit. Subtracting the common bin start gives the two required witnesses. Require the first witness to agree with the true mask on the output slot. The difference projects from \(U_0\cap U_1\), at cost at most \(290D/\Lambda\). Finally split once more along the slot kernel into the prescribed critical representative. The first and last splittings each use a factor \(t^{10}\). The total is bounded by
\[
              3072t^{-5}+290t^{-4}<t^{-3}.
\]
An ordinary change of critical representative, pole inclusion followed by representation, or restriction to a shorter slot requires only a single ordinary splitting. Here the containing width is at most \(256\).
\end{proof}

\subsection{Prescribing seven columns}

For each of the six nonconstant path columns use an independent scalar section of width \(1-8c\), with finite mass one and archimedean pole \(-8c\). Use one scalar section of width one for the constant column. All coefficients are taken modulo \(m\). On one nonconstant column first prescribe the column \(A_i=\gamma_i^{-1}\) on each jet of \(I\), multiplying by the scalar input. Prescribe the next vector by right multiplication \(B_j(v)=v\gamma_j\) of the intermediate vector on the jets of \(J'\). These are global prescriptions using the original embedding. At either step, each output coordinate gives one obstruction in the cokernel of Lemma~\ref{lem:masks}. Where a solution exists it is unique. Over all columns the cost is at most
\begin{equation}\label{eq:global}
                 2\cdot7^2 D\kappa<5390\cdot2^{-250}.
\end{equation}
Sum the final vectors including the constant input in the width-one profile. Encode this sum as in Definition~\ref{def:code}.

\begin{lemma}[Zero fiber for the mixed modulus]\label{lem:zero}
If the initial sides are all less than \(3^k\), zero encoded sum implies that all scalar inputs vanish.
\end{lemma}
\begin{proof}
Invert the sector matrices at duration one to recover the vanishing of the raw sum. Reduce modulo three. Within each table the coefficient matrix is constant at this modulus, since all the points lie over one prescribed low lift. By the two global injections, the effect on the initial scalar at this modulus is precisely multiplication by the associated basis column. The constant and the six nonconstant columns form a basis modulo three. Thus all seven inputs vanish modulo three, using also the inclusion of the narrower profile. The two intermediate families then vanish modulo three by the same reading injections.

For \(3\mid q\), use the exact sequence
\[
 0\longrightarrow\Z/(q/3)\xrightarrow{\cdot3}\Z/q
              \longrightarrow\Z/3\longrightarrow0 .
\]
Apply it to the wires, jet kernels and quotients, keeping the same geometric tables. Dividing all input, intermediate and output sections by three gives the same equations at modulus \(q/3\), including the equation of vanishing sum. Repeat \(k\) times, starting at \(m\). Thus the inputs vanish modulo \(3^k\). The small-side property recovers zero modulo \(m\). No assertion about the columns being constant modulo \(n\) is needed.
\end{proof}

\subsection{Local comparison at a common pole}
We give the operation order, since a pointwise inverse on coefficients need not induce an inverse on a finite slot. In a fixed sector and patch put
\[
 P(v)=\sigma^{-1}(v\rho_*^{-1}),\qquad
 P^{[-1]}(v)=\sigma(v)\rho_*,\qquad
 a_i=\alpha_i^{-1},\qquad b_j(v)=v\beta_j .
\]
By the relative path factorizations in Hypothesis~\ref{hyp:geom},
\(A_i=P a_i\) and \(\sigma B_j=b_jP^{[-1]}\).
Write a subscript for the matrix obtained by summing the individual jet masks weighted by their prescribed entries on one table. This is the local implementation of the global reading by \cite[Lemma 30.4 and Proposition 30.6]{SAC2}. In particular global jet agreement implies local jet agreement, and the full local readings determine the output.

Let \(\tau_b\) increase the pole by \(b\), moving both ends of the slot. The multiplication rule on a single table is
\[
              M_I N_I=\tau_{a_*}(MN)_I.
\]
Indeed products of individual masks select intersections after accounting for the two pole costs. Thus \(P_{J'}^{[-1]}P_{J'}=\tau_{2a_*}\). At total pole increase \(4a_*\), before the fixed output change of basis, the encoded column is
\[
 b_{J'}P_{J'}^{[-1]}P_I a_I
     =\tau_{2a_*} b_{J'}a_I+
                 b_{J'}P_{J'}^{[-1]}(P_I-P_{J'})a_I .
\]
This identity uses multiplication on each individual table. It never interchanges operators on \(I\) and \(J'\).

Use nonnegative residues of the matrix entries of \(P\) and expand them in \(D\) bits. A bit selects a union of patches. The difference of the masks for one bit has length of image at most \(\eps\) by Lemma~\ref{lem:masks}, including sector weights. This remains valid after restriction to duration \(144\) and under pre- and post-composition. The error for one column has image length at most \(7^2D\eps\). Requiring every error to vanish therefore costs at most
\begin{equation}\label{eq:rank}
                       7^3D^2\eps\le343/t^2
\end{equation}
bits. This pays for the large pointwise coefficient matrices without bounding their entries over the integers. The equality persists on raising the pole to zero since \(4a_*<8c\), and on shortening to duration one.

\section{Charging by degree and completing the estimate}\label{sec:finish}
\begin{proposition}\label{prop:lower}
For \(x\ge28300\), under Hypotheses~\ref{hyp:wire} and \ref{hyp:geom},
\[
                    7\log_2L-E_7\le6(2920+112u)+12 .
\]
\end{proposition}
\begin{proof}
Take the six nonconstant input sides to be
\[
               S=\left\lfloor L/(M^2 t^{84})\right\rfloor
\]
and the constant side to be \(\lfloor L/2\rfloor\).
These are positive and less than \(3^k\). In detail,
\(M^2t^{84}=2^{2920+112u}\) and \(\log_2 L>x-3\).
For \(u=16\) the exponent is \(4712\). For \(u\ge17\), use
\(x>2^{u-2}-3/2\), whose successive increments exceed \(112\).
Thus in all cases \(L>2M^2t^{84}\).

After the restrictions \eqref{eq:global} and \eqref{eq:rank}, the local expression uses only the relative labels. A signed integer coefficient of absolute value less than \(Q\), where \(Q\) is a power of two, is a difference of two binary expansions. For each bit use a mask selecting the appropriate subset of that table, independently in each sector. By Lemma~\ref{lem:digit}, the side factor after recombining the digits is at most \(2Qt^{20}\). Identity entries can be handled by a single mask.

The grading \(0,1,2\) of \(\mathcal P\) has dimensions \(1,5,1\).
In the first layer a degree-\(i\) output uses the coefficient budget \(M^i\). In the second layer a degree-\(i\) to degree-\(j\) entry is zero if \(j<i\), and uses at most \(M^{j-i}\) otherwise. Thus along each route to degree \(j\) the coefficient budget is \(M^j\), including the diagonal cases. We have used the grading on the relative operations only. The action of the full Galois group need not preserve a splitting of the filtration.

Each layer sums at most seven entries. Across the two layers allow four additional ordinary splittings with factor \(t^{10}\) each. One may use the duration-\(144\) critical representative with finite pole mass \(144-h\) for archimedean pole \(h\) after each layer, then a common pole increase to zero and a final shortening to one. The initial scalar wire is included directly at the initial pole. The common maximum of the profiles has width less than \(146\). This accounts for both required output durations. Using the output change of basis from Section~\ref{sec:paths}, the six nonconstant columns together therefore have side at most
\[
                6\cdot14^2\cdot122\,M^2t^{80}S\le L/2 .
\]
The constant column remains the augmentation basis vector. At duration \(144\) its contribution is a direct inclusion at the same pole, and it already fits the shorter box. Hence the total side is at most \(L\).

The number of bit masks and additional splittings is bounded by
\[
          4(1460+14u)\cdot7(7+49)+4\cdot49<2^{26}u.
\]
Each degree-two entry needs at most \(4\log_2 M\) operations for its two unsigned expansions. Summing the costs, including \eqref{eq:global} and \eqref{eq:rank}, gives
\begin{equation}\label{eq:cost}
                 5390\cdot2^{-250}+343/t^2+2^{26}u/t^3<1
                 \qquad(u\ge16).
\end{equation}
The initial product has entropy \(\log_2\lfloor L/2\rfloor+
6(1-8c)\log_2 S\). Lemma~\ref{lem:zero} and the capacity rules give
\[
                 E_7\ge\log_2\lfloor L/2\rfloor+
                         6(1-8c)\log_2 S-1.
\]
Each floor loses at most one bit, \(48cD<1\), and \(\log_2 S\le D\). Substitution gives the asserted upper bound on the loss.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose \(x\ge28300\). Propositions~\ref{prop:upper} and \ref{prop:lower} imply
\[
                 x-8<7\log_2 L-E_7\le 6(2920+112u)+12.
\]
At \(u=16\) the upper bound is \(28284\), while \(x-8\ge28292\).
At \(u=17\) the upper bound is \(28956\) and \(x>2^{15}-3/2\).
Thereafter the exponential lower bound on \(x\) gains more than \(672\) at each step. This contradiction gives \(x<28300\). Since \(B\le3n\) by Lemma~\ref{lem:den}, the denominator bound follows. If \eqref{eq:interval} holds, then \(|A-B|<10^{8520-9000}<1\). As \(A-B\) is an integer, \(A=B\).
\end{proof}

\paragraph{Scope of the argument.}
The implication just proved uses exactly one rational coordinate and a specified integral class at each coefficient prime. It does not require a dimension bound for the full motivic group, a finite presentation by Steinberg relations, or a table of first-order congruences at large primes. The cost estimate concerns a particular family of finite coefficient diagrams. We make no claim about arbitrary integral left inverses or about the leading coefficient of a general elliptic regulator. The distinction between the cited SAC results and their quantitative implementation in Hypotheses~\ref{hyp:wire} and \ref{hyp:geom} is essential for review.

\appendix
\section{Quantitative geometry for the two readings}\label{app:geometry}
We detail the proposed adaptation of \cite[\S\S12--13]{SAC3} to the path quotient in Hypothesis~\ref{hyp:geom}. Rates are upper bounds \(\exp(Kb+o(K))\) at fixed modulus and fixed cover as the sufficiently divisible integer \(K\) tends to infinity. Logarithms in rates are natural.

\subsection{The pencil and a flat comparison}
On the completion of the twist,
\[
 Y=\sqrt{77}\,x_E s,\qquad
 Y^2=(x_E^2+5x_E+1)(x_E^2+9x_E+1).
\]
Write \(\pi:B_3\to E'\) for the low cover of the twist. The finite group has \(m^6\) elements for odd \(m\). It surjects on all five linear coordinates and the commutator of the first two peripheral loops gives \(-2\) in the centre. Modulo three the four peripheral images have order three, giving \(2g(B_3)-2=4\cdot729(1-1/3)\). Over the low layer the path tower admits a geometric composition series with prime cyclic quotients. Adjoin \(\sqrt{x_E-2}\), ramified at the simple zeros over 2. Write \(C\) for the completion, \(N=2(m/3)^6\) for its relative degree over \(B_3\), \(d=1458\) for the degree of the base pencil \(x_E:B_3\to\mathbf P^1\), and \(\mathcal L=x_E^*\OO(1)\). Upstairs use sections of \(\mathcal L^{Kw/d}\), of dimension \(NKw+O_C(1)\). The tables lie over two specified lifts of \(o\) to \(B_3\). Use \(z=x_E-1\), the affine frame and the branch of \(o\).

Write \(\dd\zeta=\dd x_E/(\Omega Y)\) in a rectangular uniformization with periods \(1,iT'\). The real corners form a cyclic group of order four in the identity component. The arc \(x_E>0,Y>0\) joins adjacent corners, with midpoint \(o\) by inversion. Thus
\[
 1<\Omega=4\int_0^\infty\dd x_E/Y<8,\qquad 2^{-6}<T'<2^6 .
\]
For the first bound use \(1+x_E^2\le Y\le6(1+x_E^2)\). A primitive imaginary period goes around the segment between the two negative roots closest to zero. The distances to the other roots are between 4 and 10 there, so the arcsine integral gives the second bound. The spherical speed \(|\dd x_E|/(1+|x_E|^2)\) is at most 64 times flat speed. The middle horizontal circle and four vertical circles at gap midpoints give a graph retract of the punctured torus. Its five basic loops have lengths less than 512 and stay at distance at least \(2^{-7}\) from the punctures. Their lifts join any two lifts of \(o\) by a path of length below \(2^{20}\).

Use \(\dd\dd^c=\Delta\,\dd A/(2\pi)\), \(\nu=\dd A/T'\), \(\mu_B=\pi^*\nu/729\). Put \(r=2^{-24}\). Let \(\lambda_a\) equal \(\min(0,\log(|\zeta-a|/r))\) on the indicated disc and zero elsewhere. We can arrange
\begin{align*}
 \dd\dd^c g_a&=\delta_a-\nu,& |g_a-\lambda_a|&<2^{150},\\
 \dd\dd^c g_X^B&=\delta_X-\mu_B,& |g_X^B-\lambda_X|&<2^{202}
\end{align*}
for torus points \(a\) and each lift \(X\) of \(o\), respectively. Cut off the logarithm smoothly between \(r\) and \(2r\) with first two derivatives in the rescaled variable bounded by \(2^{12}\). After removing the point mass the Poisson correction has Laplacian bounded by \(2^{70}\). On mean-zero modes the eigenvalues have absolute value at least \(2^{-12}(j^2+k^2)\). Parseval with normalized area and \(\sum'(j^2+k^2)^{-2}<32\) bounds the correction by \(2^{90}\).

For distinct lifts \(X,R\) solve \(\dd\dd^c v=\delta_X-\delta_R\). With \(V=v-\lambda_X+\lambda_R\), integration against the two boundary circle measures gives
\[
 \mathcal E=\int|\nabla V|^2=2\pi(V(R)-V(X)).
\]
Both interior restrictions are harmonic. Join the centres by fewer than \(2^{48}\) radius-\(r\) discs with steps at most \(r/2\). Adjacent means differ by at most \(100\sqrt{\mathcal E}\), by the disc Poincar\'e inequality with constant \(4r\) and a common subdisc of radius \(r/2\). Thus \(\sqrt{\mathcal E}<2^{60}\). Set \(V(X)=0\). Removing the untruncated logarithm out to radius \(2r\) leaves a harmonic function of gradient norm at most \(\sqrt{\mathcal E}+\sqrt{2\pi\log2}\) there. The gradient mean value bound gives variation below \(100(\sqrt{\mathcal E}+3)\) on the smaller disc. By the exterior maximum principle \(|V|<2^{200}\). Take \(g_X^B=(\pi^* g_o+\sum_{R\mid o}v_{X,R})/729\), with \(v_{X,X}=0\).

Write \(A=\mathcal L/d\) in additive metric notation. Give \(A\) the metric \(h\) for which the log norm of the affine frame in \(dh\) is \(\pi^*(g_{Q_1}+g_{Q_2})\), with \(Q_1,Q_2\) the two poles on the base torus. The curvature is \(\mu_B\). The difference from the pencil maximum metric is below \(2^{160}\) in log norm. Indeed \(\log|x_E|\) is the zero Green sum minus the pole sum plus a constant controlled at \(o\). Adding \(\log^+|x_E|\) to the pole sum gives a maximum of sums whose singular discs are disjoint. If \(h_X\) is the metric on \(\OO(X)\) with log norm \(g_X^B\) on the canonical section, \(h-h_X\) is flat. Put \(Z=16z\). The radius \(r\) disc lies inside \(|Z|<1\) by the speed bound. On \(|Z|\le2\) compare \(g_X^B-\log|Z|\) with the log frame norm of \(h\) by harmonicity and boundary values to get \(|g_X^B-\log|Z||<2^{205}\). Only the metrics use fractional powers.

\subsection{Forward and inverse rates}
Use the splitting basis of \cite[pp.~89--92]{SAC3}. In the disc at \(o\),
\[
 s^2=1+\frac{18z^2}{77(1+z)}+\frac{z^4}{77(1+z)^2},\qquad x_E-2=-(1-z).
\]
The two square roots exist on open discs with radii \(r_2=1/4,r_7=1/7,r_{11}=1/11\), otherwise 1, over the completed algebraic closures. Lift directly through the \(m^6\) path tower. A prime cyclic step at the residue prime \(p\) costs a factor \(p^{-3}\) in radius by the unit root estimate in \cite[p.~90]{SAC3}. Other steps cost nothing. Thus radius \(r_p p^{-18v_p(m)}\) suffices. The pencil monomials have Gauss norm at most one, and fixed factors contribute rate zero. Cauchy on \(|z|=1/4\) gives the complex bound. Through depth \(3w\) the rates satisfy
\[
 \sum_p F_p\le3w(\log308+18\log m),\qquad
 F_\infty\le(w/d)\log(5/4)+3w\log4<5w .
\]
The simultaneous jet kernel for equal depths has dimension at most one by degree zero. Each block has row fraction \(1/N\). By the proof of \cite[Cor.~12.3]{SAC3} the global normalized cokernel length is at most \(\kappa=(23+54\log m)w\). We use the uniform bound for \(D\kappa\) throughout.

Distribute depths \(s_i+s_{i'}=2w\) across each pair. As on pp.~90--91 of \cite{SAC3}, antisymmetrize a sum of dipoles to obtain an odd potential \(u_*\) harmonic off the endpoints, with singular terms \((1-s_i/w)\log|Z|\). Let \(M_*\) be its maximum outside the unit discs. The function \(M_*+1-u_*\) is positive outside the half discs by the harmonic maximum principle.

Connect a maximizing point on \(|z|=1/16\) to its partner. Follow the short arc to the positive real axis using discs of radius \(1/40\), then the real segment to \(1/4\) with radius \(z/2\), then to \(3/4\) with radius \(1/5\). Circle \(1\) at distance \(1/4\) with discs of radius \(1/5\) and retrace the approach. The path before the paired cover has trivial monodromy. All open discs avoid the half discs and branching. With steps of at most half the current radius the count is at most \(2(16+7+5)+16=72\), since \((5/4)^7>4\). Harnack gives \(2M_*+1\le3^{72}<2^{115}\). By oddness and the maximum principle at radius two the regular terms are bounded by \(2^{117}\).

Add \(Kw(u_*-g_X^B)\) to the log norm of \(Kw h\). This makes it flat off the endpoints with singular terms \(-Ks_i\log|Z|\), and regular part bounded by \(2^{209}Kw\). Impose zero coefficients from \(\lfloor Ks_i\rfloor\) through \(\lceil Ks_i\rceil\) inclusive, at most \(2N\) conditions. If \(J\) is the maximum absolute retained coefficient in \(z\), the Taylor polynomials in \(Z\) have adjusted norm at radii one and two at most \(J\exp(2^{211}Kw+o(K))\). The remainder divided by \(Z\) has subharmonic log norm across the centre. Hence at radius one the remainder norm is at most half its maximum at radius two. Taking the maximum of the adjusted norm on the exterior, absorbing one half and returning to the pencil frame gives inverse rate \(R=2^{220}w\). Here one uses the pencil sup and coordinate norms at rate zero as in \cite[p.~90]{SAC3}. The min--max principle gives this bound off \(O_C(1)\) singular directions.

Take depth \(2w\) at one point, zero at its partner and \(w\) elsewhere. Extending the output by zero then projecting the inverse gives the single-point right inverse with the same bounded-rank convention. In an orthonormal stack the conversion back to Taylor rows costs \(5w\). Thus the rate for reconstruction is at most \(R+5w\). Selectors choosing one point per pair permit the required depth variations. Any singleton is the intersection of two selections, so \cite[Prop.~30.6]{SAC2} gives the common pole cost \(a_*=2(R+5w)<c\).

\subsection{A potential of exponent seven eighths}
Use the integral image of the path group with five linear coordinates \(V\) and one quadratic coordinate \(W\). In this paragraph \(a_1,b_1\) are the two winding rows of absolute row sums at most 10. The cross term in multiplication is \(a_1(V)b_1(V')\). In particular left translations are affine. We describe a smooth left-equivariant map \(U=(V,W)\) to the real group on the corresponding infinite cover, equal to the identity on the chosen lift of \(|z|\le1/4\). Use \(\rho=2^{-16}\) and flat coordinates \(q\) at the holes. In \(0<|q|\le\rho\) take
\[
 U=g\exp\big((\arg q/2\pi)\log p_0\big),\qquad
 h_0=1+\log(2\rho/|q|),
\]
where \(p_0\) is the positive peripheral loop of a reference lift and \(g\) accounts for the sheet. Continue the angle on the lift. Both exponential and logarithm truncate after degree two. Outside \(2\rho\) set \(h_0=1\), cutting the logarithmic term off in between.

For explicit derivative bounds take a rectangular periodic grid of spacings between \(2^{-23}\) and \(2^{-22}\). Use squares of four spacings centred at distance at least \(\rho/2\) from the holes. Put weight one on the inner two spacings, taper to zero, and normalize the sum.
 In units of the transition length a smooth cutoff with first two derivatives below \(2^{12}\) is obtained by mollifying a linear ramp on \([1/4,3/4]\) with a smooth nonnegative probability density supported in \([-1/8,1/8]\) of sup norm below 32. The sum is at least one for distances \(\ge\rho\), with at most 25 terms, and normalized derivatives through order two are below \(2^{100}\) by the quotient rule. Average the constant identity on chosen reference lifts, extended by left translation. Interpolate with the angular model on the annuli and with the identity on the chosen base disc out to \(|z|=3/8\), extending equivariantly. The cutoff derivatives obey the same bound since \(|\dd x_E/\dd\zeta|<2^8\) there and the second derivative is \(\Omega^2(Y^2)'(x_E)/2\) of absolute value below \(2^{20}\).

For the reference paths use simple tree paths on the graph followed by at most two segments in a punctured rectangle, with at most one arc around a hole. The relative word length of overlapping choices is below \(2^{30}\). Indeed radial projection to the rectangle boundary crosses at most four edges for a segment avoiding its centre, a full arc goes around once, and a grid square meets at most four rectangles. For the base-disc adjustment use radial paths in \(z\). Their flat length is less than one since \(|Y|>2\), and their distance from the holes exceeds \(2^{-10}\) by the spherical speed bound. Subdivide into at most \(2^{17}\) pieces and replace each by a chord in a hole-free radius \(2^{-15}\) disc. Each chord crosses at most four rectangles. This also allows for both ends and the fixed tree paths.

A word of length \(j\) has linear coordinates bounded by \(j\) and quadratic coordinate by \(100(j+j^2)\). Hence on a chosen reference patch all constants and the angular model on a bounded branch have coordinates below \(2^{100}\). On the annulus the first two derivatives of the angular model are bounded by \(2^{160}\) using \(\rho^{-1},2\rho^{-2}\) for the angle. After the convex interpolation the linear values are still below \(2^{100}\), and the derivatives through order two below \(2^{300}\). In the relative map \(U(\zeta)^{-1}U(\zeta')\) at \(\zeta'=\zeta\), the additional quadratic derivative is
\(-a_1(V(\zeta)) b_1(\partial^j V(\zeta'))\), \(j=1,2\). Thus \(2^{410}\) bounds the relative derivatives independently of the lift.

Put
\[
 S=(h_0^4+\textstyle\sum V_i^4+W^2)^{1/4},\qquad
 G=S^{7/8}+2^{300}h_0^{7/8}.
\]
At \(S=S_0\) divide \(h_0,V,W\) locally by \(S_0,S_0,S_0^2\), respectively. Translating back introduces only the linear value times a relative first-coordinate derivative in the quadratic slot. Thus all normalized first and second derivatives are bounded by \(2^{430}/S_0\) in the core. In the deep part use \(\log q\) coordinates. The relative group element is \(\exp(\Delta\theta\log p_0)\) with angle in turns. The linear and quadratic coordinates of \(\log p_0\) are bounded by \(2^{31},2^{80}\), respectively. The linear coordinates and \(h_0\) are affine, so the quadratic second derivatives do not pick up the left translation. The normalized first and second bounds there are \(2^{95}/S_0\) and \(2^{95}/S_0^2\).

At unit fourth-power sum the first and second partial derivatives of its \(7/32\)-power in the seven variables are below 100. The chain rule gives
\[
 |\Delta S^{7/8}|\le 2^{880}\quad\text{in the core},\qquad
 |\Delta S^{7/8}|\le 2^{215}S^{-9/8}\quad\text{in the ends}.
\]
There are at most \(2(7+49)\) terms after scaling. In the core the first two derivatives of \(h_0\) are bounded by \(2^{105}\), so the correction contributes less than \(2^{520}\). In the ends it contributes \(-2^{300}(7/64)h_0^{-9/8}\). The result is superharmonic there. Using \(1/(729T')>2^{-16}\) yields
\[
                              \dd\dd^cG\le 2^{920}\mu_B .
\]

\subsection{Peak sections and the partition}
Set \(T_0=2^{1420}t^7\), so \(T_0^7>(4H)^8\). In \(G\le4H\) the linear and quadratic coordinates are bounded by \(T_0,T_0^2\). The ratio of two points in a fibre has bounds \(2T_0,202T_0^2\), so \(2^{11}T_0^2<m\) gives embedding in the finite path cover. This last inequality follows at \(u=16\) from \(x\ge28300\), then from \(x>2^{u-2}-3/2\). The sublevel is compact since \(h_0\) excludes the ends and bounded group coordinates permit only finitely many sheets over a compact core. Translate to each centre, cap by a smooth nondecreasing concave function identical up to \(H\) and constant beyond \(2H\), then pull back to \(C\). This preserves the upper curvature bound. The capped \(G_C\) is at least \(H\) outside the peak region and is \(1+2^{300}\) in the centre disc.

For \(P\) the table \(I\) point on \(B_3\), use \(l=\lfloor Kw(1-\eta)\rfloor\). Cut off \(Z^j\) times the frame for \(0\le j<l\) between radii one and two at a single lift. If \(s_*\) is the result, solve
\[
 \bar\partial v=(\bar\partial s_*)/\sigma_P^l
       \quad\text{in } \mathcal L^{Kw/d}(-lP)
\]
using pullbacks and the log metric
\(l(h-h_P)+(Kw-l)(h'+\alpha G_C)\). Here \(h'\) mixes \(h\) with a positive metric upstairs with positive weight below \(1/2\) and log difference at most one. The first term is flat, and the second retains strict positivity since \(\alpha 2^{920}=2^{-30}\). For the fixed cover \(Kw-l\) tends to infinity and absorbs the canonical curvature. The weighted \(L^2\) argument in \cite[p.~96]{SAC3} thus has rate zero. On the annulus use \(2^l\) for the monomial, \(2^{206}\) for \(|g_P^B|\), \(2^{161}\) for the unit log frame and \(\alpha G_C<1\). The right side and solution have rates at most \(2^{212}w\). Multiplying back by \(\sigma_P^l\), whose unit log norm is bounded above by \(2^{202}\), gives a holomorphic section \(s_*-\sigma_P^lv\) with the desired jet and zero jets through order \(l-1\) at the other centres. The resulting metric is \(lh+(Kw-l)(h'+\alpha G_C)\). Its \(L^2\) rate is at most \(2^{216}w\), also valid for the sup norm by the mean value estimate on discs of radius \(1/K\). On returning to pencil coordinates the rate is at most \(2^{220}w\) globally, with the following subtraction off the peak:
\[
                         \alpha\eta wH=2^{40}/20000 .
\]

In each sector join group labels by right steps of integral loops of linear and quadratic sizes at most \(4T_0,512T_0^2\) and by their inverses. This includes the label of any test disc meeting a centre's peak relative to that centre, since the map \(U\) is constant on the reference disc. Take a uniformly random order of the group and a common uniform integer radius from 1 to \(R_0=t^7\). Assign each vertex the first element within that radius. For radius \(j\) the probability of failing to share a part with all neighbours is at most \(\log(|B(j+1)|/|B(j-1)|)\) by considering the first element of the larger ball. The mean is at most \(2\log(m^6)/R_0<60/t^6<\eta\). Average over the \(N\) centres of table \(I\) alone, counting partners with multiplicity, and fix an assignment retaining a fraction at least \(1-\eta\).

The labels relative to a part's first element and their inverses are products of at most \(R_0\) steps. Each inverse step has quadratic size at most \((512+1600)T_0^2\). Products thus have bounds \(4R_0T_0,2^{14}(R_0T_0)^2\). Since \(M=2^{1460}t^{14}>2^{35}R_0T_0\), the inverse-loop column has entries below \(M^j\) in degree \(j>0\) and constant entry one. Right multiplication has identity diagonal blocks, vanishes for output degree below input degree, and has entries below \(M^{j-i}\) from degree \(i\) to degree \(j>i\).

For each colouring of the parts by two bits, take for each test bit the span of retained peaks of the opposite bit in table \(I\). This one space tests \emph{both} tables. The two spans together occupy a limiting fraction at least \((1-\eta)^2\) by their distinct jets. On unit vectors the coefficients are the centre jets with rate at most \(5w\). The number of summands is \(O_C(K)\). All discs of the tested bit miss the relevant peaks. Cauchy at \(|z|=1/8\) through depth \(2w\), the frame change and the coefficient bound together cost at most \(12w\). For each deep read intersect the test space with the inverse image of the complement of the exceptional left singular directions. This costs only \(O_C(1)\) dimensions at fixed modulus. The orthonormal read then has rate at most
\[
 2^{220}w-\alpha\eta w H+12w+R<-20000 .
\]
The relative codimensions sum to at most \(1+2\eta\). Thus the one-table estimate in \cite[Lemma~30.8]{SAC2} applies since \((200+2a_*)/20000+1/2<1\). Summed with sector weights the rank cost is at most \(2\eta(200+a_*)<t^{-4}\).

\section{Arithmetic checks and numerical comparison}\label{app:arith}
We give details behind Hypothesis~\ref{hyp:arith} and the separate test \eqref{eq:interval}. All coefficient comparisons with rational motives use the realizations and polarizations of \cite[Definition 7.14]{SAC3}. The application of these comparisons and the integral edge maps remains part of the proposed argument.

\subsection{The two traces and all valuations}
Use \(X=-4x_E y_E,\ V=4(x_E-y_E)(1+x_E y_E)\). Then
\(\dd X/V=\dd\log x_E/(y_E-1/y_E)\). This is the minimal differential, as is seen on \(b^2+ab=a^3+10a^2+a\) by \(X=4a,V=4(2b+a)\). On \(x_E=e^{-i\theta}\) take the negative outer root. The resulting simple closed curve has positive imaginary period. It is primitive since its period is nonzero. For the differential
\(\eta_2(g,h)=\log|g|\dd\arg h-\log|h|\dd\arg g\)
the integral divided by \(2\pi\) is \(\mu\) by Jensen's formula.

Let \(N_0=231\). Write \(\alpha_p=(-,+,-)\), \(\beta_p=(-,-,-)\) in order \(3,7,11\) and extend multiplicatively on divisors. The eta exponents for \(u_T,v_T\) are \(3\alpha_j,\beta_j\). They satisfy the weight, congruence and square conditions for modular functions and are rational by their expansions at infinity. For either unit \(g\) and its sign system \(\chi\),
\[
                    g(W_Q\tau)=g(\tau)^{\chi_Q}\quad (Q\mid N_0).
\]
For a check including phases choose \(W_Q=(Q,b;N_0,Qd)\) with \(Qd-bN_0/Q=1\). Put \(e=(j,Q)\), \(r_j=jQ/e^2\). Then \(j W_Q\tau\) is the action on \(r_j\tau\) of
\((e,jb/e;N_0/(er_j),Qd/e)\). For entries \((A,B;C,D)\) its eta multiplier has phase divided by \(\pi\) equal to \((A+D)/(12C)-s(D,C)-1/4\), with \(s\) the Dedekind sum. The exponent-weighted sums are even integers for each unit and \(\prod e^{-\mathrm{exponent}}=1\). See \texttt{replay/cusps.py}. At infinity \(u_T,v_T\) start with \(q^{20},q^{-5}\), respectively, and leading coefficient one. In particular the units descend through \(W_{33}\). The normalized modular map \(\phi\) below has \(W_{33}\)-invariant differential. The difference \(\phi W_{33}-\phi\) is a constant, zero by the fixed point of the representative \((66,-19;231,-66)\). This gives the degree-ten map \(\pi_T\) out of the quotient. The full pushforward is \(2T\) by the projection formula.

Here is a check of vertical tameness which avoids an explicit equation for an Atkin--Lehner quotient. On \(X_0(N_0)\) put
\[
 U_0=u_T+1/u_T,\quad V_0=v_T+1/v_T,\quad
 r=1/V_0,\quad J_0=U_0/V_0^4.
\]
The only poles of \(U_0,V_0\) are the eight cusps, of orders 20 and 5 respectively. At each cusp in the transported parameter \(q\), \(r\in q^5(1+q\Z[[q]])\) and \(J_0\in1+q\Z[[q]]\).

Take the characteristic polynomial \(Z^{40}+\sum_{i=1}^{40} b_i(r) Z^{40-i}\) of \(J_0\) over \(\Q(r)\). Its coefficients have no finite poles, and \(\deg b_i\le4i\), since \(r^{-4}J_0=U_0\) is regular over \(r=\infty\). At \(r=0\), the completed algebra is a product of the eight local factors. In each factor \(\Z[[q]]\) is free over \(\Z[[r]]\) on \(1,q,\ldots,q^4\), by successive division into blocks of five coefficients. Multiplication by \(J_0\) reduces to a unipotent operator modulo \(r\), as \(q^5=0\) there. Consequently \(b_i\in\Z[r]\) and the polynomial at zero is \((Z-1)^{40}\).

Both \(r,J_0\) belong to the quotient field \(\Q(X_0(N_0)/W_{33})\), where the same monic equation holds. For any discrete valuation of that field, if \(V_0\) is integral then so is \(U_0\), by multiplying the polynomial relation by \(V_0^{160}\). In this case both units have valuation zero. If \(V_0\) has a pole, \(J_0\) has residue one. Invert the slots as needed so both have poles. Their orders have ratio four and the first slot divided by the fourth power of the second has residue one. The tame sign is even. Thus we have trivial tame symbols directly on the quotient, without dividing a statement about \(2T\) by two. Tameness passes to the whole-symbol trace by norm compatibility.

The rational lift to a regular proper model uses the coniveau sequence for \(K_2\). The first differential is the tame boundary, and the possible second target is a subquotient of the sum of finite residue field \(K_1\)'s, zero over \(\Q\). Take the weight-two component on the generic fibre. This supplies the model criterion of \cite[Lemma~24.3]{SAC5}. For the ordinary integral classes one uses the unit cup products on the open curves, zero residues at the missing points, and the integral trace on geometric \(H^1\). The degree-zero boundary module injects into the sum of induced Tate modules. Its first Galois cohomology still injects since the quotient \(\Z_\ell(1)\) has no invariants. In this sum the residues are the Kummer images of the tame symbols.

\subsection{The real normalization}
Write \(\omega_f=2\pi i f(\tau)\dd\tau\) for the normalized newform of \(E\). We give the finite checks for the map and period scale so that neither the modular degree nor a conjectural special value is used to choose the multiplier.

In \texttt{replay/periods.gp} the kernels for eigenvalues at 2 and 3 reduce the modular-symbol dimension from 65 to 6 to 2. The star eigenvectors \(A_+,A_-\) in these lines are a basis in the integral lattice returned by \href{https://pari.math.u-bordeaux.fr/dochtml/html/Modular_symbols.html}{PARI's \texttt{mslattice}}. Their values on the two paths from infinity to \(2/231,16/231\) are the rows of \(M_1=(1,0;1,-1)\), and on the path to zero the row is \((1/4,0)\). Both of the first paths close, and the matrix is unimodular, so they generate the period image. The absolute pairing on the saturated basis is 20.

For the endpoints \(a/c'\) of these loops choose \(a d'\equiv1\bmod c'\). Splitting at height \(1/c'\) gives integrals of \(\omega_f\)
\[
 \sum_{j\ge1}\frac{a_j}{j}e^{-2\pi j/c'}
 \big(e^{2\pi i j a/c'}-e^{-2\pi i j d'/c'}\big).
\]
With \(v=e^{-2\pi/c'}\), the error past 1400 is at most \(4v^{1401}/(1-v)\) by \(|a_j|/j\le2\). Put \(a_\pm=(7\pm\sqrt{33})/2\). The primitive positive real and positive imaginary period lengths are
\[
 \Omega^+=\frac{2\pi}{\operatorname{AGM}(a_+,a_-)},\qquad
 \Omega^-=\frac{2\pi}{\operatorname{AGM}(a_+,\sqrt{a_+^2-a_-^2})}.
\]

Dividing the two components by these periods gives a matrix \(P_1\) within \(10^{-11}\) entrywise of \(M_1\) by \texttt{replay/periods.py}. For a minimal rational parametrization \(\phi\) sending the cusp at infinity to \(O\), choose the sign so \(\phi^*\omega_E=C_1\omega_f\) with positive integral \href{https://arxiv.org/abs/1911.09446v3}{Manin constant}. It factors through the optimal quotient followed by a cyclic rational isogeny (a noncyclic kernel contains a full prime torsion subgroup). The latter degree is at most 163 by the \href{https://arxiv.org/pdf/1509.00528}{rational isogeny classification}. The optimal quotient has connected kernel, so \(C_1P_1\) is integral with cyclic cokernel of this order. Thus \(C_1\le12\) by the determinant. Integrality gives \(C_1 P_1=C_1 M_1\), and cyclicity gives \(C_1=1\). The period pairing now gives degree 20. Star symmetry and the path to zero give \(L(f,1)/\Omega^+=1/4\).

For the regulator scale use the unfolding of Mellit \cite[\S3]{Mellit}. Let \(\mathcal E(\tau,s)\) denote the full-level real Eisenstein series with leading term \(y^s\), \(y=\Im\tau\), and set
\[
 F(\tau,s)=\sum_{j\mid N_0}\alpha_j\mathcal E(j\tau,s),\qquad
 B_v=(2\pi i)^{-1}v_T'/v_T .
\]
The Kronecker limit formula gives \(F(\tau,1)=-4\log|u_T|/\pi\). At infinity the coefficient of \(y^s\) is \(\prod_{p\mid N_0}(1+\alpha_p p^s)\). The eight cusp terms differ by the corresponding signs \(\alpha_Q\), as follows by permuting the indices \(j\).
 For real \(s>1\), subtracting the matching cusp Eisenstein series leaves an \(L^2\) eigenfunction with negative eigenvalue, hence zero. The signs of \(B_v\) and \(f\) are \(\beta_Q\) and \(\alpha_Q\beta_Q\). Unfolding and then continuing gives
\[
 \int_{X_0(N_0)} F(\tau,s) B_v\overline f\,\dd x\,\dd y
 =-\frac{8\Gamma(s+1)N_0^s}{(4\pi)^{s+1}}
       \frac{L(f,s)L(f,s+1)}{\zeta(2s)} .
\]
Indeed the positive coefficients of \(B_v\) are \(-\sum_{j\mid(n,N_0)}\beta_j j\sigma_1(n/j)\). At a good prime with \(X=p^{-s-1}\) the numerator of the local Rankin series is \(1-p^2X^2\). At each bad prime \(a_p=-\alpha_p\beta_p\), and combining the leading factor with the correction gives \((1+\alpha_p p^s)(1-\alpha_p p^{-s})/(1-p^{-2s})=\alpha_p p^s\). The product of the three signs is one.

Write \(I=\int\log|u_T| B_v\bar f\,\dd x\,\dd y=3N_0 L(f,1)L(f,2)/(4\pi^3)\). Integration by parts, with no boundary contribution by exponential decay, gives
\[
 -2\pi\Omega^+ R_E(\phi_*\{u_T,v_T\})
     =\int\eta_2(u_T,v_T)\wedge\bar\omega_f=-8\pi^2 I .
\]
The real cycle has zero regulator by conjugation and the primitive cycles are oriented in real, positive imaginary order. Since the root number is positive, \(L'(E,0)=N_0L(f,2)/(4\pi^2)\). This gives \(R_E(T)=3L'(E,0)/2\).

\subsection{The two-adic tests}
For precision we give the descent and the independent primitivity check separately. We use the local conditions and integral edge convention of
Dummigan, Golyshev, de Jeu and Kerr \cite[\S\S7, 9--10]{DGJK}. Their integer-parameter conclusion is not assumed for \(4/7\).

Quotienting \(E\) by \((0,0)\) gives \(Y'^2=X'(X'-33)(X'-49)\) with \(X'=X+41+16/X\). Setting \(x'=(X'-49)/49\), \(y'=Y'/343\) gives
\[
 E_0:y'^2=x'(x'+1)(x'+16/49).
\]
Put \(A_0=E_0[2^\infty](-1)\), with finite local conditions induced from \(V_2 E_0(-1)\). In the basis \(P=(0,0),Q=(-1,0)\) a two-torsion Selmer class lifts to a pair of square classes \((D_1,D_2)\) on \(A_0[2]\). The connecting images of the rational two-torsion already contain \(({-1},1),({-33},1)\). Indeed with \(v=4/7\), halve \(P\) by \((v,v(v+1))\), and \(P+Q\) by
\[
 (-v^2+v\sqrt{v^2-1},\,i(v(v^2-1)-v^2\sqrt{v^2-1})).
\]
The inverse Tate twist cancels the sign on \(i\) and conjugation of the radical adds \(P\).

At odd good primes inertia acts trivially on the entire divisible module, so both classes have support in \(-1,2,3,7,11\). At the real place the twisted coboundaries map into the identity component before twisting, so \(D_2>0\).
 At 3 and 11 the model \(y^2=x(x+16)(x+49)\) has nonsplit type \(I_2\). The inertia invariants of \(A_0\) split into a divisible line with Frobenius \(-1\) and the order-two group generated by the singular point \(Q\). This follows from the Tate parameter of valuation two. The rational finite condition is zero, so the local connecting image is supported on the \(P\) row, as the local invariant points are exactly the four global two-torsion points. Thus \(D_2\) is a local square at both primes, giving \(D_2=1\). At 7, split type \(I_4\), the point \(P\) is singular and maps nontrivially to the unramified Tate quotient. Hence \(D_1\) is unramified there.

At 2 the model \(w^2+zw=z^3+(4/49)z^2+z/49\) has ordinary good reduction. The dual untwisted cohomological representation \(V_2 E_0(-1)\) has zero de Rham quotient by \(\mathrm{Fil}^0\) and zero invariants. Thus its finite condition is zero. In the ordinary \'etale quotient of \(A_0\) the invariant group has order two by the inertial inverse cyclotomic twist. Its generator is the reduction of \(P\), and its connecting image is the class of \(-1\) by the rational half of \(P\). Hence \(D_1\) or \(-D_1\) is a square at 2. The remaining possibilities \(D_1=\pm1,\pm33\) are in the connecting kernel. This kills all two-torsion in the indicated Selmer group of \(A_0\), hence the group itself. Division by powers of two now gives zero rational dual Selmer group. Indeed the resulting coboundary equations modulo \(2^j\) can be solved with lifts converging in the rational module by evaluating at a single good Frobenius without eigenvalue one.
 By the global duality dimension formula and the rational isogeny,
\(\dim H^1_f(\Q,V_2E(1))=2-1=1\), from the de Rham quotient at 2 and invariants at infinity. This uses rational dimensions only. The split Betti line adds one dimension to the strict group by \cite[(4.2) and \S61]{SAC3}.

For primitivity take \(\theta=\{-1,X\}\), \(X=-4x_Ey_E\). It is unramified since \(\mathrm{div}(X)=2[(0,0)]-2[O]\). The torsion of \(H_2\) has order at most two. Its source is \(E[2^\infty](1)^{G_{\Q}}\), with a single nonzero rational point at order two. Halves have \(X=\pm4\) and are real, so the cyclotomic sign prevents an invariant lift. For the arithmetic tests see \texttt{replay/two.py}. Use the difference of evaluations at \(x_E=2,-2\) over the reals, plus the difference at \(x_E=2,4\) over \(\Q_2\), on the mod-two symbol. In the latter case take the large root of
\(y_E+1/y_E=-(7+x_E+1/x_E)\).
Compare the two actual mod-two cups on the common open curve. If their edges agree there, their difference comes from the ground field by Hochschild--Serre, since the open geometric curve has vanishing second cohomology. Paired evaluations kill these constants. This uses no lifting assertion for arbitrary integral edge classes. Compare (9.4), Proposition 9.5 and (10.5) of the cited work. In multiplicative Hilbert notation the two tests give
\[
 \begin{array}{c|cc}
 &\xi&\theta\\\hline
 \R\ (2,-2)&-&-\\
 \Q_2\ (2,4)&+&-
 \end{array}
\]
Indeed at the two finite inputs the odd units of \(y_E\) are \(1,3\bmod8\) respectively, by solving \(y_E=-d(1-d^{-2}+O(d^{-4}))\) with \(d=7+x_E+1/x_E\). Thus the class of \(\theta\) realizes the nonzero torsion. If \(z_{\xi,2}\) were twice a class modulo torsion, its open edge modulo two would be zero or equal to the edge of \(\theta\). The displayed pair of signs excludes both possibilities.

\subsection{The real interval}
The script \texttt{replay/interval.py} uses the model \([1,10,0,1,0]\), checks the conductor and root number, and uses PARI/GP coefficients, testing the Hecke recursions and small prime point counts. The walk expansion is
\[
 \mu=\log 7-\sum_{j\ge1}\frac{\binom{2j}{j}^2}{2j\,49^j}.
\]
This follows by expanding the logarithm on the torus and taking constant terms. Its tail past \(b\) is bounded by \((16/49)^{b+1}/(2(b+1)(1-16/49))\). Write \(c_1=9,\ \beta=4\pi^2/(231c_1)\) and \(q=e^{-\beta}\). Splitting the Mellin integral at \(\beta\) in the variable \(2\pi\Im\tau\), then using the Fricke involution, gives
\[
 \tfrac12 L'(E,0)=\frac{231}{8\pi^2}
      \sum_{j\ge1}\frac{a_j q^j(1+j\beta)}{j^2}
         +\frac12\sum_{j\ge1}a_j E_1(c_1 j),
 \qquad E_1(z)=\int_z^\infty e^{-v}\frac{\dd v}{v}.
\]
For cutoffs \(m_1,m_2\) these two tails are bounded by
\[
 \frac{231}{4\pi^2}
 \frac{(\beta+1/(m_1+1))q^{m_1+1}}{1-q},
 \qquad \frac{e^{-c_1(m_2+1)}}{c_1(1-e^{-c_1})}.
\]
Use \(b=18964,\ m_1=1137780,\ m_2=2317\). Evaluate \(E_1(z)=-\gamma-\log z-\sum_{i\ge1}(-z)^i/(i\,i!)\) by exact rational binary splitting through \(K_1=99330\).
 Since \(e c_1 m_2/(K_1+1)<3/5\), the total weighted Taylor remainder is at most \(m_2(m_2+1)(3/5)^{K_1}/2\). Include each omitted tail as a symmetric interval. Arb ball arithmetic with these parameters gives
\[
 \mu=1.90064319524418150588\ldots,\qquad
 \left|\frac{L'(E,0)}{2\mu}-1\right|<10^{-9000}.
\]
This is a finite enclosure, independent of the interpolation estimates.

\end{document}